\documentclass[12pt,letterpaper]{article}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{enumitem,etoolbox}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={A heteroclinic threshold for the replicator dynamics in four-by-four games},pdfauthor={Ruixue Yuan and Zhenyu Sun}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\cont}{cont}
\DeclareMathOperator{\rank}{rank}
\newcommand{\one}{\mathbf{1}}
\newcommand{\T}{\mathsf{T}}
\newcommand{\bx}{\widehat x}
\newcommand{\by}{\widehat y}
\newcommand{\R}{\mathbb R}
\newcommand{\HH}{\mathcal H}
\title{A heteroclinic threshold for the\\ replicator dynamics in four-by-four games}
\author{Ruixue Yuan and Zhenyu Sun}
\date{}

\begin{document}
\maketitle
\vspace{-1.35em}
\begin{abstract}
In a family of strict four-by-four games, the preference graph stays fixed while the content of its unique sink equilibrium changes stability under the replicator dynamics. This set consists of states in which at least one player assigns zero probability to action~$4$. Every trajectory except the excluded pure corner approaches this set exponentially, with a prefactor depending on the initial state. There is no pure or mixed local source.

Action~$4$ pays~$a$ against one of the first three actions and~$-r$ against the other two. The favored action differs between players. For~$0<a,r\le10^{-8}$, attraction is uniform on a neighborhood exactly when~$a\le6r$, and the worst error decays exponentially exactly when~$a<6r$. At equality we prove an inverse-power lower bound on the worst error in every neighborhood. Above the threshold the set is Lyapunov unstable. The proof compares the players' cumulative payoffs at successive switches near a heteroclinic cycle. At equality the two lower time averages for action~$4$ vanish along the backward reference orbit. Stability follows from the probability of a mismatch during each switch.
\end{abstract}
\begingroup
\makeatletter
\patchcmd{\l@section}{1.0em}{0.42em}{}{}
\makeatother
\small\setlength{\baselineskip}{12.2pt}
\tableofcontents
\endgroup

\section{Introduction}
Can every trajectory near a set converge to it exponentially while the set itself is unstable? For the replicator dynamics the answer is yes even when the set is the content of the unique sink equilibrium of a strict bimatrix game. In the family studied here, changing two payoff levels without changing any pure preference produces three regimes. The worst error over a neighborhood can decay exponentially, converge to zero more slowly than any exponential, or fail to converge to zero.

The distinction comes from the time a trajectory can spend near successive pure profiles. Whenever both players use action~$4$ away from the pure corner~$(4,4)$, one of them can suppress~$4$ by comparing it with a mixture of supported alternatives. When some of those actions have very small initial probabilities, this comparison gives poor control over transients. Time averages along orbits approaching a heteroclinic cycle then set the threshold for uniform attraction.

\subsection{The game and the threshold}

Write~$[n]=\{1,\ldots,n\}$ and let~$\Delta_n$ be the probability simplex on~$[n]$. The payoff matrices~$A$ and~$B$ of the row and column players define the replicator flow~$\varphi_t$ on~$X=\Delta_4\times\Delta_4$ by
\begin{equation}\label{flow}
 \dot x_i=x_i\big((Ay)_i-x^\T Ay\big),\qquad
 \dot y_j=y_j\big((B^\T x)_j-x^\T By\big)\,.
\end{equation}
Every support is preserved in both time directions. We call a game \emph{strict} if each player has distinct payoffs for all actions against each pure action of the opponent. An edge of the preference graph is a unilateral change of action that weakly increases the deviating player's payoff. A \emph{sink equilibrium} is a strongly connected component~$H$ with no outgoing edge. Its \emph{content} is the union of all product faces whose vertices belong to~$H$,
\begin{equation*}
 \cont(H)=\{(x,y)\in X:\supp x\times\supp y\subseteq H\}\,.
\end{equation*}

We use the uniform notion of attraction in~\cite[Definition 3.2]{BS}. A nonempty compact invariant set~$D$ is \emph{attracting} if some relative neighborhood~$V$ of~$D$ satisfies
\begin{equation}\label{uniform}
 \lim_{t\to\infty}\sup_{w\in V}\dist(\varphi_t w,D)=0\,.
\end{equation}
An inclusion-minimal attracting set is a \emph{minimal attractor}. One can take~$V$ open and forward invariant by replacing an open attracting neighborhood with its forward saturation. Indeed the supremum at time~$t$ on the saturation is bounded by the supremum over all times~$u\ge t$ on the original neighborhood. Uniform attraction implies Lyapunov stability by continuity on bounded time intervals.

The core of our game has three actions. Each player earns a small positive payoff from action~$4$ against just one core action. This action differs between players. Both incur a large loss if they play~$4$ together. Set
\begin{equation}\label{game}
\begin{aligned}
 C&=\begin{pmatrix}0&2&-1\\-1&0&2\\2&-1&0\end{pmatrix},&
 b&=\frac1{100}(0,1,2)^\T,& c&=10^5\,,\\
 d&=(a,-r,-r)^\T,& e&=(-r,a,-r)^\T,& 0&<a,r\le10^{-8}\,,\\
 A&=\begin{pmatrix}C&b\\d^\T&-c\end{pmatrix},&
 B^\T&=\begin{pmatrix}C&b\\e^\T&-c\end{pmatrix}.&&
\end{aligned}
\end{equation}
Let~$p=x_4$, $q=y_4$ and~$Z=pq$. We study
\begin{equation*}
 H=[4]^2\setminus\{(4,4)\},\qquad K=\cont(H)=\{Z=0\}\,.
\end{equation*}
In the sum of the two~$\ell^1$ metrics the distance to~$K$ is the cost of moving the smaller of~$p$ and~$q$ to the core. Thus
\begin{equation}\label{distance}
 2Z\le\dist((x,y),K)=2\min(p,q)\le2\sqrt Z\,.
\end{equation}

A \emph{local source} of~$H$ is a point in~$K\cap Y$ that is a quasi-strict Nash equilibrium of~$(-A,-B)$ on a subgame face~$Y\not\subseteq K$~\cite[Definition 2.1]{BP}. At such a point each player uses only actions of minimum payoff in the original subgame, and every unused action in the subgame has strictly higher payoff.

\begin{theorem}\label{rps:threshold}
All games in~\eqref{game} have the same strict preference graph. Its unique sink equilibrium~$H$ has no pure or mixed local source. For every~$w\ne(4,4)$ there is a finite~$C(w)$ such that
\begin{equation}\label{pointwise}
 \dist(\varphi_t w,K)\le C(w)e^{-rt}\qquad(t\ge0)\,.
\end{equation}
The behavior on neighborhoods of~$K$ is as follows.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If~$a<6r$, there are~$\varepsilon,\lambda>0$ and~$0<\theta<1$ such that
\begin{equation*}
 Z(w)\le\varepsilon\quad\Longrightarrow\quad
 Z(\varphi_t w)\le Z(w)^\theta e^{-\lambda t}\qquad(t\ge0)\,.
\end{equation*}
\item If~$a=6r$, then~$K$ is a minimal attractor. There are~$C_0,N>0$ such that for every neighborhood~$V$ of~$K$ there is a time~$T_V$ with
\begin{equation*}
 \sup_{w\in V} Z(\varphi_t w)\ge C_0(1+t)^{-N}\qquad(t\ge T_V)\,.
\end{equation*}
\item If~$a>6r$, some~$w\notin K$ satisfies~$\dist(\varphi_{-t}w,K)\to0$ as~$t\to\infty$. In particular, $K$ is Lyapunov unstable.
\end{enumerate}
Consequently~$K$ is a minimal attractor if and only if~$a\le6r$.
\end{theorem}

We say that~$K$ has \emph{uniform exponential decay} if, on some neighborhood~$V$, the distance to~$K$ at time~$t\ge0$ is at most~$M e^{-\gamma t}$ for constants~$M,\gamma>0$ independent of the starting point in~$V$. By~\eqref{distance} this holds exactly when~$a<6r$. The prefactor in~\eqref{pointwise} may depend on the initial state. At~$a=6r$, in any neighborhood avoiding~$(4,4)$, no fixed initial state can witness the lower bound for all large times.

\subsection{Local sources and time averages}

Biggar and Shames~\cite[Theorem 5.2]{BS} showed that the content of a strongly connected component lies in a single chain component of the replicator flow. A separate question is whether the content of a sink equilibrium attracts a neighborhood. Biggar and Papadimitriou~\cite[Section~4]{BP} asked whether instability must be witnessed by a local source. In the three-player example of Abbadi, Laraki and Mertikopoulos~\cite[Proposition~2 and Remarks~4 and G.2]{ALM}, there is no pure local source, but a mixed one remains. Theorem~\ref{rps:threshold}\textup{(iii)} gives a negative answer for Lyapunov instability even when mixed sources are allowed. The distinction from pointwise attraction matters here. In every game in the family, all points of the invariant open set~$X\setminus\{(4,4)\}$ approach~$K$.

To see where the factor~$6$ comes from, reverse time and start both players at the same nonuniform mixture with support~$\{1,2,3\}$. The lower limit of the time average of each core probability is~$1/7$. Thus the lower limit of the average payoff of action~$4$ is~$(a-6r)/7$ for each player. The two minima occur at different phases of the cycle. Section~\ref{switch:sec} compares the corresponding scores at different times to exclude backward half-orbits that stay close to~$K$ while remaining outside it when~$a\le6r$. Section~\ref{lift:sec} uses the boundary motion to construct interior trajectories above and at the threshold. Scaling time and logarithmic probabilities gives the exponential estimate in Section~\ref{sec:exp}.

A simpler test asks whether one fixed product of positive powers of~$p$ and~$q$ contracts over a common time interval. Proposition~\ref{weights} shows that this happens exactly when~$a<r$. Section~\ref{sec:comparisons} also gives a pair of games with the same preference graph and double-difference rank two for each player, one with uniform exponential decay and the other with instability.

\section{The sink and its basin}\label{sec:sink}

\subsection{Dominance on each support}

The six off-diagonal core profiles form the improvement cycle
\begin{equation*}
 (1,2)\to(1,3)\to(2,3)\to(2,1)\to(3,1)\to(3,2)\to(1,2)\,.
\end{equation*}
Against any pure core action, the diagonal payoff~$0$ and the payoff to action~$4$ (either~$a$ or~$-r$) lie strictly between~$-1$ and~$2$. Hence each diagonal core profile and each profile with exactly one action~$4$ lies on a two-edge path between vertices of the cycle. Against action~$4$ the three entries of~$b$ are distinct and exceed~$-c$. These comparisons fix the entire graph and give~$H$ as its only sink equilibrium.

Let~$I,J\subseteq[3]$ be the sets of core actions used by the two players. Throughout the paper core indices are read cyclically, so that~$C_{i,i+1}=2$ and~$C_{i,i-1}=-1$.

\begin{lemma}\label{dom}
If~$I,J$ are nonempty, at least one player has a mixture of her own supported core actions that beats action~$4$ by at least~$r$ against every supported core action of the opponent and against action~$4$.
\end{lemma}
\begin{proof}
Every core mixture has the required advantage against~$4$. A player with all three core actions can use their uniform mixture, which earns~$1/3$ against every core action.

Suppose one player uses just one core action, say~$I=\{i\}$. If~$i-1\in J$, the column player can earn~$2$ against~$i$. Otherwise~$J\subseteq\{i,i+1\}$. If~$i\notin J$, the row player earns~$2$ against the only core action in~$J$. If~$i\in J$, both players can use~$i$. Choose a player whose payoff from~$4$ against~$i$ is~$-r$, which is possible since at least one of~$d_i,e_i$ is negative. Playing~$i$ earns~$0$ against~$i$ and~$2$ against~$i+1$. The argument with the players exchanged uses the same property of~$d_i,e_i$.

It remains to consider~$I=\{i,i+1\}$ and~$J=\{j,j+1\}$. If~$i\notin J$, the uniform mixture on~$I$ earns~$1$ against~$i+1$ and~$1/2$ against~$i-1$. If~$j\notin I$, the column player has the corresponding mixture. In the remaining case~$i=j$, so the preceding choice of a player who can use~$i$ applies again.
\end{proof}

Any subgame face meeting the complement of~$K$ allows both players to use~$4$. At a point of~$K$ with both core supports nonempty, Lemma~\ref{dom} rules out a Nash equilibrium of the negated subgame, since a mixture of used actions earns strictly more than an available action. If one player plays~$4$ purely, the other uses only core actions and each earns more than~$-c$ against~$4$. Thus no local source exists.

For~$w\notin K$ with both core supports nonempty, suppose the row player has the mixture~$\alpha$ of Lemma~\ref{dom}. In forward time, \eqref{flow} gives
\begin{equation*}
 \frac{d}{dt}\sum_{i\in I}\alpha_i\log\frac{p}{x_i}
 =(Ay)_4-\sum_{i\in I}\alpha_i(Ay)_i\le-r\,.
\end{equation*}
Since~$x_i(t)\le1$, we obtain~$p(t)\le p(0)e^{-rt}\prod_{i\in I}x_i(0)^{-\alpha_i}$. A column mixture bounds~$q(t)$ in the same way. If one player plays~$4$ purely and the other uses a core action, that action alone gives the bound for the latter player. This proves~\eqref{pointwise}, including the invariant case~$w\in K$.

\subsection{Two criteria for attraction}

The pointwise estimate deteriorates as a supported action approaches extinction. To test uniform attraction we follow trajectories backward.

\begin{lemma}\label{pre:back}
For a continuous flow on a compact metric space, a nonempty compact invariant set~$D$ is attracting if and only if it has a compact neighborhood~$V$ such that
\begin{equation*}
 \{w:\varphi_{-t}w\in V\text{ for all }t\ge0\}=D\,.
\end{equation*}
\end{lemma}
\begin{proof}
If~$D$ attracts uniformly, take~$V$ inside an attracting neighborhood and apply~\eqref{uniform} to the initial points~$\varphi_{-t}w$. Conversely, suppose points tending to~$D$ can leave the interior of~$V$ in forward time. Their first exit times tend to infinity by continuity and invariance. Any limit of a convergent subsequence of exit points lies on~$\partial V$ and has its whole past in~$V$, a contradiction. Thus the forward orbits of some neighborhood of~$D$ stay in~$V$. If attraction there is not uniform, take endpoints at times tending to infinity that stay a fixed positive distance from~$D$. An accumulation point again has its whole past in~$V$.
\end{proof}

\begin{lemma}\label{pre:min}
In a strict bimatrix game, the content of a sink equilibrium is a minimal attractor whenever it is attracting.
\end{lemma}
\begin{proof}
Let~$D\subseteq\cont(H)$ be attracting. In the relative interior of any face, choose one reference action per player. The log ratios of the other positive probabilities to their respective reference probabilities are Euclidean coordinates. Each velocity in these coordinates depends only on the opponent's strategy. The divergence vanishes, so the flow preserves Lebesgue volume in these coordinates.

Choose a face~$F$ of least dimension meeting~$D$. Then~$D\cap F$ is compact in the relative interior of~$F$. On~$F$, uniform approach to~$D$ implies uniform approach to~$D\cap F$ by compactness. If~$\dim F>0$, take a compact neighborhood~$N$ of~$D\cap F$ in the relative interior, inside the attracting neighborhood. For large~$T$ the compact set~$\varphi_T N$ lies in the relative interior of~$N$ in~$F$, leaving out a nonempty open subset of~$N$. This contradicts volume preservation.

Thus~$D$ contains a vertex. The open edge of each strict unilateral improvement has its tail as its backward limit. By Lemma~\ref{pre:back}, any point whose past converges to~$D$ lies in~$D$ (apply the lemma sufficiently far in the past). Closedness and strong connectivity now put every vertex of~$H$ in~$D$.

We finish by induction over faces~$F\subseteq\cont(H)$. Suppose~$\partial F\subseteq D$ but~$F\setminus D\ne\varnothing$. Let~$V$ be an open attracting neighborhood of~$D$. By connectedness of~$F$, we can choose a nonempty relatively open set~$W$ with~$\overline W\subseteq(V\cap\operatorname{relint} F)\setminus D$. For some~$T>0$, $\varphi_t W\cap W=\varnothing$ for all~$t\ge T$. Hence the sets~$\varphi_{-nT}W$ are pairwise disjoint. For large~$n$ they avoid a fixed neighborhood of~$D$, since that neighborhood maps uniformly close to~$D$ at time~$nT$. They therefore lie in a common compact subset of the relative interior of~$F$, which cannot contain infinitely many disjoint sets of the same positive volume.
\end{proof}

\section{Switches in backward time}\label{switch:sec}

To prove attraction when~$a\le6r$, we will rule out a backward orbit outside~$K$ that stays close to~$K$ forever. Along any such orbit the players must spend nearly all their time on matching core actions. The leading action changes cyclically. We compare the two players at successive switches, since the payoffs~$d$ and~$e$ favor different actions.

\subsection{Logarithmic coordinates and cumulative payoffs}

In this section a prime denotes differentiation in backward time. Put~$\eta=1/(10c)$ and suppose~$0<pq\le\eta$ on a whole backward half-orbit. On the fixed supports of the two players let~$h_i=-\log x_i$ and~$k_j=-\log y_j$. Then
\begin{equation}\label{gaps}
 \begin{aligned}
 h_i'&=(Ay)_i-u,& u&=x^\T Ay,\\
 k_j'&=(B^\T x)_j-v,& v&=x^\T By\,.
 \end{aligned}
\end{equation}

We specify how much of this description the estimates require. In Section~\ref{sec:exp} we will also encounter nonnegative, locally absolutely continuous functions~$h_i,k_j$ indexed by fixed sets of actions containing~$4$ on both sides. We call these actions \emph{retained}. We allow measurable probability vectors~$x,y$ supported on the retained sets. We require~\eqref{gaps} and the following bounds almost everywhere,
\begin{equation}\label{envelope}
 x_i\le e^{-h_i},\qquad y_j\le e^{-k_j},\qquad pq\le\eta\,.
\end{equation}
The first two inequalities apply to retained actions. All estimates up to and including Lemma~\ref{bounded} use only these conditions on~$[0,\infty)$. In particular, a retained action need not have positive probability.

Write~$\bx,\by$ for the first three coordinates of~$x,y$. We use the cumulative masses
\begin{equation*}
 X_i(t)=\int_0^t x_i,\quad Y_i(t)=\int_0^t y_i\quad(i\le3),\qquad
 P(t)=\int_0^t p,\quad Q(t)=\int_0^t q\,,
\end{equation*}
and write~$X_c=(X_1,X_2,X_3)^\T$, $Y_c=(Y_1,Y_2,Y_3)^\T$. The two quantities
\begin{equation*}
 E=P+Q,\qquad D(t)=\int_0^t\sum_{\substack{i,j\le3\\i\ne j}}x_i y_j
\end{equation*}
measure the cumulative use of action~$4$ and the cumulative probability of mismatched core actions, respectively. All~$O(1)$ bounds below are uniform in time along the given path.

Since~$C+C^\T=\one\one^\T-\mathrm{Id}$, the total payoff satisfies
\begin{equation}\label{total}
 u+v=D'+p(d+b)^\T\by+q(e+b)^\T\bx-2cpq\,.
\end{equation}
Subtracting the two payoffs to action~$4$ yields
\begin{equation*}
 -(h_4+k_4)'\ge D'-2a+c(p+q-2pq)\,.
\end{equation*}
Indeed the terms involving~$d,e$ become~$-(1-p)d^\T\by-(1-q)e^\T\bx$, and~$b\ge0$. As~$2pq\le\sqrt\eta\,(p+q)$, nonnegativity of~$h_4,k_4$ gives
\begin{equation}\label{mass}
 D(t)+\tfrac c2 E(t)\le 2at+h_4(0)+k_4(0)\,.
\end{equation}
Since~$a\le10^{-8}$, \eqref{mass} gives, for all sufficiently large~$t$,
\begin{equation}\label{small}
 D(t)+E(t)\le10^{-7}t,\qquad E(t)\le10^{-12}t\,.
\end{equation}

\begin{lemma}\label{support}
Both players retain all three core actions.
\end{lemma}
\begin{proof}
Write~$M_i(t)=\int_0^t x_i y_i$. Then~$\sum_i M_i\ge t-D-E$ and both~$X_i-M_i$ and~$Y_i-M_i$ lie in~$[0,D+E]$. At least one core action is therefore retained by both players.

Suppose only two are common, say~$i,j=i+1$, and put~$\ell=j+1$. Then~$M_\ell=0$. Subtracting the two row equations gives
\begin{equation}\label{gapdiff}
 h_i-h_j=O(1)+Y_i+2Y_j-3Y_\ell+(b_i-b_j)Q\,.
\end{equation}
By~\eqref{small} the difference grows at least linearly, and so does~$k_i-k_j$ by the column equations. Since~$h_j,k_j\ge0$, \eqref{envelope} gives exponential decay of~$x_i,y_i$. Thus if there are fewer than three common actions, some index~$\ell_0$ satisfies~$M_{\ell_0}(t)\ge0.99t$ for all large~$t$.

If the row player retains~$\ell_0+1$, \eqref{gapdiff} with~$i=\ell_0$ forces~$x_{\ell_0}$ to decay exponentially, a contradiction. The same applies to the column player. With~$\ell_0+1$ absent on both sides, \eqref{gapdiff} with~$i=\ell_0-1$ gives exponential decay of each retained probability of~$\ell_0-1$. Consequently~$X_{\ell_0-1},Y_{\ell_0-1}=O(1)$. If~$d_{\ell_0}=-r$, then
\begin{equation*}
 h_4-h_{\ell_0}=O(1)-(CY_c)_{\ell_0}+d^\T Y_c-(c+b_{\ell_0})Q\le O(1)-rY_{\ell_0}\,.
\end{equation*}
Here~$(CY_c)_{\ell_0}=-Y_{\ell_0-1}$. Since~$h_4\ge0$, this again forces~$x_{\ell_0}$ to decay exponentially. If~$e_{\ell_0}=-r$, the column equations give the same contradiction for~$y_{\ell_0}$. At least one case holds.
\end{proof}

With all six core coordinates available by Lemma~\ref{support}, we can now remove the average payoffs from~\eqref{gaps}. Define the row and column scores by
\begin{equation}\label{scores}
 \begin{aligned}
 U_i&=-h_i(0)-(CY_c)_i-b_iQ=-h_i(t)-\int_0^t u\,,\\
 W_i&=-k_i(0)-(CX_c)_i-b_iP=-k_i(t)-\int_0^t v\,.
 \end{aligned}
\end{equation}
Let~$U_*=\max_i U_i$ and~$W_*=\max_i W_i$. By~\eqref{envelope}, a score deficit bounds a probability,
\begin{equation}\label{lag}
 x_i\le e^{U_i-U_*},\qquad y_i\le e^{W_i-W_*}\,.
\end{equation}
We also need a bound on the smallest logarithmic coordinate on the core,
\begin{equation}\label{minh}
 \min_{i\le3}h_i\le8P+O(1),\qquad \min_{j\le3}k_j\le8Q+O(1)\,.
\end{equation}
Indeed, wherever~$\min_{i\le3}h_i>\log 6$, we have~$p\ge1/2$ and hence~$cq\le1/5$ almost everywhere. Each core payoff has absolute value at most~$2$, and the payoff to~$4$ has absolute value at most~$a+r+1/5$. Thus~$|h_i'|\le4$ there. The total length of these intervals up to time~$t$ is at most~$2P(t)$. Integration gives the first bound, and the second follows by exchanging players.

By~\eqref{total}, $2cpq\le100(p+q)$ and~\eqref{minh},
\begin{equation}\label{scoretotal}
 |U_*+W_*+D|\le110E+O(1)\,.
\end{equation}
Also~$\|X_c-Y_c\|_\infty\le D+E$ by the bounds on~$M_i$. Thus~$\|U-W\|_\infty\le3(D+E)+0.02E+O(1)$. Each column of~$C$ sums to one, so~$\sum_i U_i=-t+0.97Q+O(1)$ and~$\sum_i W_i=-t+0.97P+O(1)$. Together with~\eqref{small} these give, for all large~$t$,
\begin{equation}\label{scale}
 \max\bigg\{\|U-W\|_\infty,|U_*|,|W_*|,
 \Big|\sum_i U_i+t\Big|,\Big|\sum_i W_i+t\Big|\bigg\}\le10^{-5}t\,.
\end{equation}

\subsection{Successive ties}

A switch~$i\to j$, where~$j=i+1$, will be recorded at a time when the scores of~$i,j$ tie for first place on a specified side. We only select one tie in each of a sequence of disjoint time intervals. Neither uniqueness nor simultaneous ties on the two sides will be needed.

\begin{lemma}\label{rps:switch}
Suppose the locally absolutely continuous scores~$U,W$ satisfy the derivative identities in~\eqref{scores} almost everywhere, the probability bounds~\eqref{lag}, the estimate~\eqref{scale} for large~$t$, and~$E(t)\le10^{-12}t$ for large~$t$. There is a sequence of switches
\begin{equation*}
 3\to1,\qquad 1\to2,\qquad 2\to3,\qquad 3\to1,\quad\ldots
\end{equation*}
with the side of each tie prescribed arbitrarily. Consecutive times~$t,s$ satisfy~$1.8t\le s\le2.2t$. If the tie at~$t$ is~$U_i=U_j=U_*$, then
\begin{equation}\label{tail}
 \int_t^s x_i(u)\,du\le5E(s)+O(1)\,.
\end{equation}
The corresponding bound holds for~$y_i$ at a tie in~$W$.
\end{lemma}
\begin{proof}
At arbitrarily large times~$t$ the two highest entries of~$U$ differ by at most~$10^{-4}t$. Otherwise the leading index~$i$ is eventually fixed. By~\eqref{scale} and~\eqref{lag}, all other core actions have exponentially small probability on both sides. For~$j=i+1$ and~$\ell=j+1$ we have
\begin{equation}\label{gain}
 (U_j-U_i)'=y_i+2y_j-3y_\ell+(b_i-b_j)q\ge1-2q-4y_\ell\,.
\end{equation}
Integration contradicts the permanent lead of~$i$.

Start with such a near tie on either side, writing the pair in cyclic order~$i,j$. By~\eqref{scale} the gap between~$i$ and~$j$ on either side is at most~$(10^{-4}+2\cdot10^{-5})t$. The scores of~$i,j$ on both sides have absolute value at most~$0.001t$, and those of~$\ell$ differ from~$-t$ by at most~$0.001t$. All score differences on either side have derivatives bounded in absolute value by~$4$. Until~$t_0=1.01t$, action~$\ell$ therefore trails both others by at least~$0.9t$. By~\eqref{gain} and its column counterpart the lead of~$j$ over~$i$ at~$t_0$ is at least~$0.008t$ on both sides. The leads over~$\ell$ lie in~$[0.95t,1.05t]$.

Stop at the first time~$s_0$ when one of the latter two leads reaches~$0.001t$, provisionally stopping at~$2.2t$ if necessary. Until then~$x_\ell,y_\ell\le e^{-0.001t}$, and~\eqref{gain} keeps both leads over~$i$ above~$0.007t$. Consequently
\begin{equation*}
 \big|(U_\ell-U_j)'-1\big|\le2q+5e^{-0.001t},\qquad
 \big|(W_\ell-W_j)'-1\big|\le2p+5e^{-0.001t}\,.
\end{equation*}
Over this interval the error in either integrated estimate is less than~$0.001t$ for large~$t$. Thus the first hitting time exists and lies in~$[1.9t,2.1t]$.

By~\eqref{gain} the two leads of~$j$ over~$i$ at~$s_0$ exceed~$0.8t$. The leads over~$\ell$ are both in~$[0,0.002t]$ by~\eqref{scale}. Throughout~$[s_0,s_0+0.01t]$, action~$i$ remains exponentially unlikely. Applying~\eqref{gain} to~$j,\ell$ gives a top tie on each side within this interval. Select one on the prescribed side as~$s$. This exact tie starts the next step. Discarding the initial near tie and at most two subsequent ties gives the required starting pair.

If~$U_i(t)=U_j(t)=U_*(t)$, then on~$[t,t_0]$,
\begin{equation*}
 U_j(u)-U_i(u)\ge u-t-2E(s)-1
\end{equation*}
by~\eqref{gain}. Integrating~$\min\{1,\exp(U_i-U_j)\}$ bounds the mass of~$i$ on this interval by~$2E(s)+2$. On~$[t_0,s]$ its probability is exponentially small in~$t$. This proves~\eqref{tail}.
\end{proof}

\subsection{Comparing the two players at different switches}

Let~$C_i$ be row~$i$ of~$C$ and~$\mathbf e_i$ a coordinate vector. For~$\delta=6r-a$ we have
\begin{equation}\label{rows}
 d^\T=rC_1+3rC_3-\delta\mathbf e_1^\T,\qquad
 e^\T=rC_2+3rC_1-\delta\mathbf e_2^\T\,.
\end{equation}
Thus~$d$ is best estimated at a row tie between~$3$ and~$1$, and~$e$ at a column tie between~$1$ and~$2$. The common action~$1$ allows us to compare the two estimates across the intervening time interval.

\begin{lemma}\label{bounded}
If~$\delta\ge0$, any path satisfying~\eqref{gaps} and~\eqref{envelope} under the conditions above has bounded~$E$ and~$D$. At the selected row switches~$3\to1$ with times~$t_n$, the quantities~$\delta Y_1(t_n)$ are bounded as well.
\end{lemma}
\begin{proof}
Choose~$t=t_n$ with~$U_3=U_1=U_*$ and the next switch~$s$ with~$W_1=W_2=W_*$. At~$t$, \eqref{minh} gives~$h_4-h_1\ge-8P-O(1)$. On the other hand, by~\eqref{scores} and~\eqref{rows},
\begin{align*}
 h_4-h_1
 &=U_1+d^\T Y_c-cQ+h_4(0)\\
 &\le(1-4r)U_1-cQ-\delta Y_1+O(1)\,,
\end{align*}
where the omitted terms involving~$b$ are nonpositive. Dividing by~$1-4r$ and using~$\delta\ge0$ gives
\begin{equation*}
 U_1(t)\ge cQ(t)+\delta Y_1(t)-20E(t)-O(1)\,.
\end{equation*}
The column estimate at~$s$ gives~$W_1(s)\ge cP(s)-20E(s)-O(1)$ after dropping~$\delta X_2(s)$. To compare these scores at~$t$, use~$W_1'=x_3-2x_2-b_1p$ and~\eqref{tail},
\begin{equation*}
 W_1(s)-W_1(t)\le\int_t^s x_3(u)\,du\le5E(s)+O(1)\,.
\end{equation*}
Adding the estimates and using~$U_1(t)+W_1(t)\le U_*(t)+W_*(t)$ in~\eqref{scoretotal}, we obtain
\begin{equation}\label{compare}
 cE(t)+D(t)+\delta Y_1(t)\le200E(s)+O(1)\,.
\end{equation}

There are three switches from~$t_n$ to~$t_{n+1}$, so~$s\le t_{n+1}\le11t_n$. Since~$c=10^5$, we have~$E(t_n)\le E(t_{n+1})/500+O(1)$. After~$m$ iterations the remainder is at most~$2t_n(11/500)^m$, using~$E(u)\le2u$. Letting~$m\to\infty$ bounds~$E(t_n)$ uniformly in~$n$. Monotonicity bounds~$E$ everywhere, and~\eqref{compare} gives the remaining assertions.
\end{proof}

\paragraph{The cost of a switch.}
Return to a genuine backward orbit with~$0<pq\le\eta$. Boundedness of~$E$ and bounded derivatives imply~$p,q\to0$. At~$t_n$ the row probabilities conditional on the core are proportional to~$e^{U_i}$ by~\eqref{scores}. Two of them are tied for the maximum and each is at least~$1/3$. Since score differences have bounded derivatives, both stay above a fixed~$\gamma>0$ on intervals of fixed positive length about~$t_n$. On each such interval the probability of a match conditional on both players using core actions is at most the largest conditional row probability, hence at most~$1-\gamma$. It follows that~$D'\ge\gamma(1-p)(1-q)$ there. The intervals are eventually disjoint, contradicting boundedness of~$D$.

Thus no such orbit exists for~$a\le6r$. Applying Lemma~\ref{pre:back} with~$V=\{Z\le\eta\}$ and then Lemma~\ref{pre:min} proves minimal attraction throughout this range. At~$a=6r$ the term~$\delta Y_1$ in~\eqref{compare} vanishes. The positive cost of each actual switch is what rules out an infinite backward orbit in this case.

\section{From a boundary cycle to interior orbits}\label{lift:sec}

We construct interior orbits to prove instability above the threshold and a lower bound on the worst error at equality. The reference motion is a backward orbit on the diagonal of the core. Its time averages determine the threshold, while the time spent away from the vertices controls the error in following this motion from the interior.

\subsection{Time averages on the diagonal}

On~$p=q=0$ with~$\bx=\by=z$, the backward equation is
\begin{equation*}
 z_i'=z_i\big(-(Cz)_i+m(z)\big),\qquad
 m(z)=z^\T Cz=\sum_{i<j}z_i z_j\,.
\end{equation*}
The vertices and open edges form a heteroclinic cycle in the order~$1\to2\to3\to1$. Fix a nonuniform interior initial point~$z(0)$, and write
\begin{equation*}
 V(t)=\int_0^t z(s)\,ds,\qquad J(t)=\int_0^t m(z(s))\,ds\,.
\end{equation*}
Integration gives
\begin{equation}\label{Veq}
 \log z_i(t)=\log z_i(0)-(CV(t))_i+J(t)\,.
\end{equation}

Time averages near heteroclinic cycles can accumulate along the boundary of a polygon~\cite{Gau}. In this example the expanding and contracting eigenvalues at each vertex are~$1$ and~$-2$. The triangle in~\cite[Eq.~(3.6)]{GH} therefore has vertices given by the cyclic permutations of~$(1,2,4)^\T/7$. We derive the coordinate minima directly, keeping a bound on~$J$ that will be needed at equality.

\begin{lemma}\label{avg}
For every such orbit, $J(t)=O(\log(2+t))$ and
\begin{equation*}
 \liminf_{t\to\infty}\frac{d^\T V(t)}{t}
 =\liminf_{t\to\infty}\frac{e^\T V(t)}{t}
 =\frac{a-6r}{7}\,.
\end{equation*}
\end{lemma}
\begin{proof}
We first show that~$J(t)=o(t)$. The identity
\begin{equation*}
 (\log(z_1z_2z_3))'=-1+3m(z)
\end{equation*}
makes the product nonincreasing. Its initial value is strictly below the maximum at the uniform point. The orbit thus stays a positive distance from that point, the unique maximizer of~$m$ with value~$1/3$. The product tends to zero. Every weak limit of the occupation measures~$t^{-1}\int_0^t\delta_{z(s)}\,ds$ is supported on the boundary and is invariant, since a fixed time shift changes averages of bounded functions by~$O(1/t)$. The motion on each open edge is strictly monotone. By Poincar\'e recurrence, every invariant probability measure on the boundary is supported on the vertices, where~$m=0$. Compactness of the space of probability measures gives the claim.

Take~$U=W=\log z(0)-CV$, where the logarithm is componentwise. Then~$U_*=\log\max_i z_i-J$ and~$\sum_iU_i=-t+O(1)$. Thus~\eqref{scale} holds, and Lemma~\ref{rps:switch} applies with~$p=q=0$. For consecutive switches~$i\to j$ and~$j\to\ell$ at times~$t,s$, \eqref{tail} gives~$\int_t^s z_i=O(1)$. The incoming mass also satisfies~$\int_t^s z_\ell=O(1)$. Indeed, up to~$s_0$ in the proof of the lemma, $z_\ell$ is exponentially small in~$t$. From~$s_0$ to~$s$ we have~$(U_\ell-U_j)'\ge1/2$ and the difference ends at zero. Thus~$z_\ell(u)\le e^{-(s-u)/2}$ on this last interval. Since~$m(z)\le z_i+z_\ell$, each switch interval adds a bounded amount to~$J$. The times grow by factors of at least~$1.8$, giving the logarithmic bound.

For any limit point~$v$ of~$V(t)/t$, \eqref{Veq} implies~$Cv\ge0$. Hence~$v_{i+1}\le2v_i$ for each~$i$, so~$1\le7\min_i v_i$. At the switches~$3\to1$ we have~$z_3=z_1\ge1/3$. Every limit along these times also satisfies~$(Cv)_3=(Cv)_1=0$, which gives~$v=(1,2,4)^\T/7$. The switches~$1\to2$ attain the minimum of the second coordinate in the same way. Now use~$d^\T v=(a+r)v_1-r$ and~$e^\T v=(a+r)v_2-r$.
\end{proof}

\subsection{An estimate with prescribed terminal data}

In the interior of~$X$ use the log ratios~$R_i=\log(x_i/p)$ and~$S_i=\log(y_i/q)$ for~$i\le3$. For~$\xi\in\R^3$ put
\begin{equation*}
 L(\xi)=\log\sum_i e^{\xi_i},\qquad
 \sigma_i(\xi)=e^{\xi_i-L(\xi)},\qquad
 \psi(\xi)=\frac{1}{1+e^{L(\xi)}}\,.
\end{equation*}
Then~$p=\psi(R)$ and~$\bx=(1-p)\sigma(R)$, with the corresponding expressions in~$S$ for the column player. The backward equations are
\begin{equation}\label{true}
 \begin{aligned}
 R'&=(1-q)(-C+\one d^\T)\sigma(S)-q(c\one+b)\,,\\
 S'&=(1-p)(-C+\one e^\T)\sigma(R)-p(c\one+b)\,.
 \end{aligned}
\end{equation}
Write~$F$ for their right-hand side. For the reference path we prescribe the same conditional core strategy~$z$ for both players and allow their total core probabilities to differ. For an offset~$M$, define~$\HH=(R^0,S^0)$ by
\begin{equation*}
 \begin{aligned}
 R^0(t)&=\log z(0)-CV(t)+(M+d^\T V(t))\one\,,\\
 S^0(t)&=\log z(0)-CV(t)+(M+e^\T V(t))\one\,.
 \end{aligned}
\end{equation*}
By~\eqref{Veq}, $\sigma(R^0)=\sigma(S^0)=z$. This path solves the equations obtained by setting the coefficients~$p,q$ in~\eqref{true} to zero. Its smaller log odds of playing a core action are
\begin{equation}\label{height}
 H_M(t)=\min\{L(R^0),L(S^0)\}=M-J(t)+\min\{d^\T V(t),e^\T V(t)\}\,.
\end{equation}

In the maximum norm there is a constant~$D_1$ independent of~$M,t$ such that
\begin{equation}\label{lip}
 \begin{aligned}
 \|\HH'-F(\HH)\|_\infty&\le D_1 e^{-H_M},\\
 \sup_{\|\xi-\HH\|_\infty\le1}\|DF(\xi)\|_\infty
 &\le D_1\big(m(z)+e^{-H_M}\big)\,.
 \end{aligned}
\end{equation}
Indeed, $L$ is~$1$-Lipschitz since its gradient is a probability vector. On each block of the unit ball both~$\psi$ and~$\|\nabla\psi\|_1$ are at most~$e^{1-H_M}$. The first bound follows by restoring the terms containing~$p,q$. For the second, each probability~$\sigma_i$ in either block is at most~$e^2 z_i$. The absolute row sum of its derivative is~$2\sigma_i(1-\sigma_i)\le2e^4 m(z)$. Differentiating the products in~\eqref{true} gives~\eqref{lip}.

For~$T>0$, solve~\eqref{true} with terminal condition~$\HH_T(T)=\HH(T)$. The vector field is smooth and bounded. On any interval ending at~$T$ on which the difference stays within the unit ball, Gronwall's inequality applied from~$T$ toward~$0$ yields
\begin{equation}\label{backgrow}
 \|\HH_T(t)-\HH(t)\|_\infty
 \le\int_t^T D_1e^{-H_M(u)}
 \exp\!\left(D_1\int_t^u\big(m(z(v))+e^{-H_M(v)}\big)\,dv\right)du\,.
\end{equation}
If the right-hand side is less than~$1/2$ throughout~$[0,T]$, continuity precludes a first exit. The integral of~$m(z)$ in the exponent is at most~$J(u)$, so its contribution grows only polynomially in~$u$.

\subsection{Instability and critical decay}

\paragraph{Above the threshold.}
Suppose~$a>6r$. Fix~$0<\beta<(a-6r)/7$. By Lemma~\ref{avg} and~\eqref{height},
\begin{equation*}
 H_M(t)\ge M+\beta t-D_2
\end{equation*}
with~$D_2$ independent of~$M$. For~$M\ge0$, $\int_0^\infty e^{-H_M(u)}\,du$ is uniformly bounded. The exponential factor in~\eqref{backgrow} is therefore at most~$D_3(2+u)^{D_4}$, with constants independent of~$M,T$. Integrating against~$D_1e^{D_2-M-\beta u}$ gives a bound~$D_5 e^{-M-\beta t/2}$. Choose~$M$ once so that~$D_5 e^{-M}<1/2$.

As~$T\to\infty$, the initial vectors~$\HH_T(0)$ have a convergent subsequence. Continuous dependence on compact time intervals gives a solution on the whole backward half-line satisfying the same bound. It starts from an interior point~$w$, and~$p,q\to0$ by the lower bound on~$H_M$. Points arbitrarily close to~$K$ thus reach the same point~$w\notin K$ in forward time. This proves Theorem~\ref{rps:threshold}\textup{(iii)}.

\paragraph{At the threshold.}
Suppose~$a=6r$. By~\eqref{Veq}, $(CV)_i\ge\log z_i(0)+J(t)$. Both row combinations in~\eqref{rows} now have nonnegative coefficients and no remainder. Hence there is a constant~$B_0>1$ with
\begin{equation*}
 H_M(t)\ge M-B_0\log(2+t),\qquad J(t)\le B_0\log(2+t)\,.
\end{equation*}
Choose~$M=M_T=A_0\log(2+T)$ with~$A_0>B_0+1+D_1 B_0$. Then
\begin{equation*}
 \int_0^T e^{-H_M(u)}\,du\le (2+T)^{B_0+1-A_0}\le1\,,
\end{equation*}
and the right-hand side of~\eqref{backgrow} is at most~$D_1 e^{D_1}(2+T)^{B_0+1+D_1B_0-A_0}$. This is less than~$1/2$ for all large~$T$.

Let~$w_T$ correspond to the terminal vector~$\HH_T(T)$. Since~$H_{M_T}(T)\to\infty$, we have~$Z(w_T)\to0$, so~$w_T$ eventually belongs to any prescribed neighborhood of~$K$. Forward time~$T$ takes it to the state corresponding to~$\HH_T(0)$. Both reference log odds at time zero equal~$M_T$. The error bound and the Lipschitz property of~$L$ give
\begin{equation*}
 Z(\varphi_T w_T)\ge(1+e^{M_T+1})^{-2}
 \ge (1+\exp(1))^{-2}(2+T)^{-2A_0}\,.
\end{equation*}
This proves Theorem~\ref{rps:threshold}\textup{(ii)} with~$N=2A_0$ and~$C_0=2^{-N}(1+\exp(1))^{-2}$.

The starting points~$w_T$ are exponentially close to~$K$. The inequalities~$Cv\ge0$ for limit points of~$V(T)/T$ give~$v_3\le 4/7$, since~$v_2\ge v_3/2$ and~$v_1\ge v_3/4$. Hence~$(d+e)^\T v=7r(1-v_3)-2r\ge r$. By~\eqref{Veq} and~$J(T)=o(T)$,
\begin{equation*}
 Z(w_T)\le\exp\big(-2M_T+2J(T)-(d+e)^\T V(T)\big)\le e^{-rT/2}
\end{equation*}
for all sufficiently large~$T$. The exact order of the worst error at equality remains open.

\section{Uniform exponential decay below the threshold}\label{sec:exp}

Assume~$\delta=6r-a>0$. To obtain a rate, we must control long finite backward orbits. The relevant time scale is the initial value of~$-\log Z$. On this scale a switch can become instantaneous, so the positive cost used at the end of Section~\ref{switch:sec} may disappear. The term~$\delta Y_1$ in~\eqref{compare} will instead give a contradiction.

\subsection{A bound on backward passage times}

\begin{lemma}\label{drop}
There are~$s_*>0$ and an integer~$n\ge1$ such that whenever~$Z(w)=e^{-s}$ with~$s\ge s_*$, there is a time~$\tau\in[0,ns]$ with~$-\log Z(\varphi_{-\tau}w)=s/2$.
\end{lemma}
\begin{proof}
Otherwise, for each positive integer~$m$ we can choose~$s_m\ge m$ and a backward orbit~$(x^{(m)},y^{(m)})$ starting at height~$s_m$ whose height stays above~$s_m/2$ for time~$ms_m$. On~$0\le t\le m$ put
\begin{equation*}
 x^m(t)=x^{(m)}(s_m t),\quad y^m(t)=y^{(m)}(s_m t),\qquad
 h_i^m=-\frac{\log x_i^m}{s_m},\quad k_j^m=-\frac{\log y_j^m}{s_m}\,,
\end{equation*}
where~$-\log 0=+\infty$. The two scalings cancel in the derivatives, so all finite coordinates have a common Lipschitz bound by~\eqref{gaps}.

Pass to a subsequence on which every initial logarithmic coordinate converges in~$[0,\infty]$. Retain those with finite limits. The probabilities of the discarded actions tend uniformly to zero on compact time intervals by the Lipschitz bound. Both fourth actions are retained. A diagonal application of compactness gives locally uniform limits~$h_i,k_j$ for the retained coordinates, with
\begin{equation}\label{heights}
 h_4(0)+k_4(0)=1,\qquad h_4(t)+k_4(t)\ge1/2\quad(t\ge0)\,.
\end{equation}

We justify the passage to the average payoffs, since the rapidly varying probabilities need not converge pointwise. Extract a further subsequence on which every primitive~$\int_0^t x_i^m y_j^m$ converges locally uniformly. The limits are Lipschitz, and their derivatives~$\pi_{ij}$ form a probability distribution almost everywhere. Denote its two marginals by~$x,y$. If~$h_i(t)>0$, then on some neighborhood of~$t$ we have~$x_i^m\le e^{-\epsilon s_m}$ for some~$\epsilon>0$ and all large~$m$. The same holds for the column coordinates. Thus almost everywhere,
\begin{equation}\label{limit}
 x_i>0\ \Longrightarrow\ h_i=0,\qquad
 y_j>0\ \Longrightarrow\ k_j=0\,,
\end{equation}
with zero probability on discarded actions. In particular~$pq=0$ by~\eqref{heights}.

Passing to the limit in the integrated equations and differentiating gives
\begin{equation*}
 h_i'=(Ay)_i-\sum_{\ell,j}\pi_{\ell j} A_{\ell j},\qquad
 k_j'=(B^\T x)_j-\sum_{i,\ell}\pi_{i\ell} B_{i\ell}
\end{equation*}
almost everywhere. A differentiable nonnegative function has zero derivative at an interior zero. By~\eqref{limit}, weighting the first identity by~$x_i$ and summing gives~$\sum_{i,j}\pi_{ij}A_{ij}=x^\T Ay$. Weighting the second by~$y_j$ gives~$\sum_{i,j}\pi_{ij}B_{ij}=x^\T By$. These two equalities suffice for~\eqref{gaps}. They require no independence of the limiting joint distribution. The bounds~\eqref{envelope} follow from~\eqref{limit}.

Apply Section~\ref{switch:sec} to these marginals, forming~$D$ from their product. Lemma~\ref{bounded} bounds~$E$ and~$\delta Y_1(t_n)$ at the selected row switches~$3\to1$. But~\eqref{scores} gives
\begin{equation*}
 2Y_2-Y_3=-U_1+O(1),\qquad 2Y_1-Y_2=-U_3+O(1),\qquad
 Y_1+Y_2+Y_3=t+O(1)\,,
\end{equation*}
since~$Q$ is bounded. Thus~$7Y_1=t-U_1-3U_3+O(1)$. At~$t_n$ both scores equal~$U_*$, so~\eqref{scale} gives~$Y_1(t_n)\ge t_n/8$ for all large~$n$. This contradicts~$\delta>0$.
\end{proof}

\paragraph{Return to forward time.}
For~$Z(w)>0$ set~$s(t)=-\log Z(\varphi_t w)$, and let~$L_0>0$ bound~$|s'|$ uniformly, as is possible by boundedness of the payoffs. Take~$s(0)>(1+nL_0)s_*$. A first time at height~$s_*$ would have to exceed~$ns_*$. Lemma~\ref{drop} would then give an earlier time at height~$s_*/2$, which is impossible. Thus~$s(t)>s_*$ for all~$t\ge0$.

From time~$t$ apply Lemma~\ref{drop} repeatedly toward time zero. Each complete interval halves the height and takes at most~$n$ times its starting height. There are finitely many complete intervals since all heights exceed~$s_*$. The last interval, truncated at time zero if necessary, starts at some height~$s_{\rm last}\le s(t)$ and has length at most~$ns_{\rm last}$. Summing the geometric series and using the Lipschitz bound on the last interval gives
\begin{equation*}
 t\le2ns(t),\qquad s(0)\le(1+nL_0)s_{\rm last}\le(1+nL_0)s(t)\,.
\end{equation*}
Averaging the two lower bounds for~$s(t)$ gives Theorem~\ref{rps:threshold}\textup{(i)} with~$\lambda=1/(4n)$, $\theta=1/(2+2nL_0)$ and any~$0<\varepsilon<\exp(-(1+nL_0)s_*)$. Invariance covers~$Z(w)=0$. This completes the proof of the theorem.

\subsection{A critical solution of the limiting equations}

At~$a=6r$, the limiting relations~\eqref{gaps}, \eqref{heights} and~\eqref{limit} admit a solution for all~$t\ge0$. For each integer~$n$, on~$[2^n,2^{n+1})$ put both players on the pure core action~$i=1+(n\bmod 3)$. Let~$V(t)$ be the integral of this common core strategy from~$0$ to~$t$. Define
\begin{equation*}
 h_i=k_i=(CV)_i\quad(i\le3),\qquad
 h_4=\tfrac12+d^\T V,\qquad k_4=\tfrac12+e^\T V\,.
\end{equation*}
The geometric series over the intervals before~$1$ gives~$V(1)=(1,2,4)^\T/7$. Doubling time doubles~$V$ and rotates its coordinates by one action. Hence on~$[2^n,2^{n+1}]$ the active coordinate of~$CV$ stays zero, the next decreases from~$2^n$ to zero, and the preceding one increases from zero to~$2^{n+1}$. By~\eqref{rows}, $h_4,k_4\ge1/2$. The two average payoffs vanish because the actions match, so differentiation verifies~\eqref{gaps} almost everywhere.

This solution has~$D=0$ throughout. Thus the limiting equations at equality allow a path of infinite duration with the scaled height bounded away from zero. Uniform attraction there follows from the time spent mixing during actual switches.

\section{Payoff comparisons and rank-two games}\label{sec:comparisons}

\subsection{Contraction of a fixed monomial}

A direct test for decay asks whether a single monomial in~$p,q$ contracts by a fixed factor over a common time interval. Its range of validity can be read off from two diagonal profiles.

\begin{proposition}\label{weights}
For the family~\eqref{game}, there exist~$\alpha,\beta,T>0$, $0<\rho<1$ and a neighborhood~$V$ of~$K$ such that~$P_{\alpha,\beta}=p^\alpha q^\beta$ satisfies
\begin{equation*}
 P_{\alpha,\beta}(\varphi_T w)\le\rho P_{\alpha,\beta}(w)\qquad(w\in V)
\end{equation*}
if and only if~$a<r$.
\end{proposition}
\begin{proof}
The forward derivative of~$\log P_{\alpha,\beta}$ on~$pq>0$ extends continuously to all of~$X$ by the payoff formula. Integrate it over~$[0,T]$ and let the initial state tend to the stationary profiles~$(1,1)$ and~$(2,2)$ in turn. Continuity over this fixed time interval gives
\begin{equation*}
 \alpha a-\beta r\le T^{-1}\log\rho<0,\qquad
 -\alpha r+\beta a\le T^{-1}\log\rho<0\,.
\end{equation*}
Adding yields~$a<r$.

Conversely, the forward logarithmic derivative of~$Z$ has the expansion
\begin{equation}\label{drift}
 \frac{d}{dt}\log Z=\sum_{i,j}x_i y_j G_{ij},\qquad
 G_{ij}=A_{4j}-A_{ij}+B_{i4}-B_{ij}\,.
\end{equation}
The three core diagonal coefficients are~$a-r,a-r,-2r$. The off-diagonal core coefficients are at most~$2a-1$, the coefficients with exactly one action~$4$ are at most~$-c$, and~$G_{44}=0$. If~$a<r$, then~$d(\log Z)/dt\le-(r-a)(1-Z)$ wherever~$Z>0$. Hence~$\{Z\le1/2\}$ is forward invariant and~$Z$ contracts there by the factor~$\exp(-(r-a)T/2)$ for any~$T>0$.
\end{proof}

In the terminology of Abbadi, Laraki and Mertikopoulos~\cite[Definition 5]{ALM}, $G_{ij}$ is the payoff flux from~$(i,j)$ to the sole excluded profile~$(4,4)$. Its maximum over~$H$ is~$a-r$. Thus~$H$ is resilient to aggregate deviations precisely for~$a\le r$, and strictly so for~$a<r$. Since~$H$ is closed under better replies, their Theorem~5 gives attraction for~$a\le r$. Theorem~\ref{rps:threshold} gives uniform exponential decay even for~$r\le a<6r$, where no fixed monomial contracts.

\subsection{Two games of double-difference rank two}

The distinction between attraction and instability persists under a rank restriction on each payoff matrix. For a~$4\times4$ matrix~$M$ define its double-difference matrix by
\begin{equation*}
 (\Delta M)_{ij}=M_{ij}-M_{i4}-M_{4j}+M_{44}\qquad(i,j\le3)\,.
\end{equation*}
Its rank is the rank of the bilinear form~$u^\T Mv$ restricted to the zero-sum subspaces~$\one^\T u=\one^\T v=0$. Changing the reference row or column only changes the corresponding basis.

\begin{proposition}\label{ranktwo}
There are two rational strict four-by-four games with~$\rank\Delta A=\rank\Delta B=2$ and the preference graph of~\eqref{game}. In both, $H$ has no local source and~$K$ is disjoint from the closure of the stationary points outside~$K$. In one game~$K$ has uniform exponential decay, and in the other it is Lyapunov unstable.
\end{proposition}
\begin{proof}
Keep~$C,b,d,e$ from~\eqref{game} with~$a=10^{-9}$, and take~$r=2a$ or~$r=a/10$. For~$z\in\{d,e\}$ put
\begin{equation*}
 \kappa_z=\frac{\one^\T z-1}{3},\qquad
 \lambda_z=C^{-\T}(z-\kappa_z\one),\qquad
 M(z)=\begin{pmatrix}C&b\\z^\T&\lambda_z^\T b+\kappa_z\end{pmatrix}.
\end{equation*}
Take~$A=M(d)$ and~$B=M(e)^\T$. Since~$C\one=\one$, we have~$\one^\T\lambda_z=1$. The last row of~$M(z)$ is the affine combination with coefficients~$\lambda_z$ of the first three rows, plus~$\kappa_z$ in each entry. Hence~$\lambda_z^\T\Delta M(z)=0$. Using row and column~$3$ as references, the core gives the minor~$\left(\begin{smallmatrix}-1&4\\-5&-1\end{smallmatrix}\right)$ of determinant~$21$. Thus both ranks are exactly two, including after transposition.

For either choice of~$r$, the vector~$z-\kappa_z\one$ has positive entries. Since
\begin{equation*}
 C^{-\T}=\frac17\begin{pmatrix}2&4&1\\1&2&4\\4&1&2\end{pmatrix},
\end{equation*}
the weights~$\lambda_z$ are positive. In particular~$\lambda_z^\T b+\kappa_z\le0.02+\kappa_z<-3/10$. Only the two corner payoffs have changed. The comparisons and the dominance proof in Section~\ref{sec:sink} still apply. They exclude all local sources and imply that the sole stationary point outside~$K$ is~$(4,4)$.

For~$r=2a$, the coefficients in~\eqref{drift} with exactly one action~$4$ are now at most~$-3/10$. The other coefficients are unchanged, so~$d(\log Z)/dt\le-a(1-Z)$ on~$Z>0$. This proves uniform exponential decay on~$\{Z\le1/2\}$ by~\eqref{distance}.

For~$r=a/10$, we have~$a>6r$. In~\eqref{true} the two occurrences of~$c$ become~$-A_{44}$ and~$-B_{44}$, respectively. These constants enter only through terms multiplied by~$q$ or~$p$. The reference path and~$H_M$ are unchanged, and~\eqref{lip} holds with a modified constant. The supercritical construction in Section~\ref{lift:sec} therefore gives Lyapunov instability.
\end{proof}

The rank-two examples use only the two stated parameter choices. The threshold in Theorem~\ref{rps:threshold} concerns the family~\eqref{game}.

\paragraph{Exact calculations.}
The accompanying Python 3 script \texttt{anc/exact\_checks.py} uses rational arithmetic to check all~$49$ pairs of nonempty core supports, the three vertices of the time-average triangle and one full cycle of the dyadic construction. It also checks the preference graph and payoff inequalities at five parameter choices in~\eqref{game} and in both examples of Proposition~\ref{ranktwo}, including the ranks in those examples. The continuous-time arguments above are independent of these finite checks.


\clearpage
\begin{thebibliography}{ALM26}
\raggedright

\bibitem[ALM26]{ALM}
O.~Abbadi, R.~Laraki, and P.~Mertikopoulos.
\href{https://proceedings.mlr.press/v306/abbadi26a.html}{What preferences can---and cannot---predict in multi-agent online learning}.
In \emph{Proceedings of the 43rd International Conference on Machine Learning}, PMLR \textbf{306} (2026), 22--68.

\bibitem[BP26]{BP}
O.~Biggar and C.~H.~Papadimitriou.
\href{https://proceedings.mlr.press/v313/biggar26a.html}{Sink equilibria and the attractors of learning in games}.
In \emph{Proceedings of the 37th International Conference on Algorithmic Learning Theory}, PMLR \textbf{313} (2026), 1--21.

\bibitem[BS23]{BS}
O.~Biggar and I.~Shames.
\href{https://proceedings.mlr.press/v201/biggar23a.html}{The replicator dynamic, chain components and the response graph}.
In \emph{Proceedings of the 34th International Conference on Algorithmic Learning Theory}, PMLR \textbf{201} (2023), 237--258.

\bibitem[Gau92]{Gau}
A.~Gaunersdorfer.
Time averages for heteroclinic attractors.
\emph{SIAM Journal on Applied Mathematics} \textbf{52} (1992), 1476--1489.
\href{https://doi.org/10.1137/0152085}{doi:10.1137/0152085}.

\bibitem[GH95]{GH}
A.~Gaunersdorfer and J.~Hofbauer.
Fictitious play, Shapley polygons, and the replicator equation.
\emph{Games and Economic Behavior} \textbf{11} (1995), 279--303.
\href{https://doi.org/10.1006/game.1995.1052}{doi:10.1006/game.1995.1052}.

\end{thebibliography}
\end{document}